\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,pdfauthor={Nazeeh Abdul-Hadi},
 pdftitle={Single-entry synthesis for multivariable quantum signal processing}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\K}{\overline{\mathbb Q}}
\newcommand{\ii}{\mathrm i}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Newt}{\operatorname{Newt}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title[Single-entry synthesis for multivariable QSP]{Single-entry synthesis for multivariable\\ quantum signal processing}
\author{Nazeeh Abdul-Hadi}
\date{December 2026}

\begin{document}
\begin{abstract}
Which Laurent polynomials occur in the upper left corner of a
single-qubit multivariable quantum signal processing circuit?
We reduce this question to one absolute factorization and a finite
list of specified-pair tests of Ito, Mori, Sakamoto and Fujii.
Simultaneous inversion fixes the translation of a spectral factor.
In squared variables, two commuting involutions on the irreducible
factors leave at most $2^{\lfloor D/2\rfloor}$ possible complements up
to phase, where $D$ is the sum of the coordinate degrees of the target.
This bound is attained at every odd $D$. For algebraic input the
procedure returns exact phase factors and signal orders or certifies
failure, including at a prescribed length. A second argument using
exposed coefficients shows that the first entry of the bidegree
$(2,2)$ example of N\'emeth and coauthors fails for every complement
at every length.
\end{abstract}
\maketitle

\section{The single-entry question}

A signal transformation often specifies only one entry of a unitary.
A negative result for one choice of the other entry then leaves a
quantifier unresolved. We remove that quantifier in the single-qubit
model of Ito, Mori, Sakamoto and Fujii \cite{Ito}. The number of
signals is prescribed and may exceed the visible degree.

Let $m\ge 2$, $a=(a_1,\ldots,a_m)$ and
$L=\C[a_1^{\pm1},\ldots,a_m^{\pm1}]$. Write $\T=\{u\in\C:|u|=1\}$.
For $F=\sum_k F_k a^k$ define
\[
 \overline F=\sum_k\overline{F_k}a^k,\qquad
 \iota F=\sum_k F_k a^{-k},\qquad F^\star=\iota\overline F .
\]
Thus $F^\star(a)=\overline{F(a)}$ on $\T^m$. Equality on this
torus is equality in $L$, by Fourier coefficient extraction.
Put $c(z)=(z+z^{-1})/2$, $s(z)=(z-z^{-1})/2$ and
\[
 A(z)=\begin{pmatrix}c(z)&s(z)\\s(z)&c(z)\end{pmatrix},\qquad
 D(u)=\begin{pmatrix}u&0\\0&\bar u\end{pmatrix}\quad(u\in\T).
\]
We use the phase factor $u=e^{\ii\phi}$ as the argument of $D$.
The specified-pair problem asks whether
\begin{equation}\label{eq:word}
 M(P,Q):=\begin{pmatrix} P&Q\\-Q^\star&P^\star\end{pmatrix}
   =D(u_0)\prod_{\nu=1}^{n}\bigl[A(a_{s_\nu})D(u_\nu)\bigr],
 \qquad 1\le s_\nu\le m .
\end{equation}
Products are written from left to right in increasing index order.
The empty product leaves $D(u_0)$. The input here consists of $P$
and $n\ge0$ alone.

\subsection*{Background and scope}
Rossi and Chuang introduced the model and studied bivariate completion
\cite{RC}. Their Theorem 2.4 prescribes real parts of two entries and
uses a stability condition. The proposed decomposition criterion has
obstructions identified in \cite{Mori,Nemeth}. In particular,
unitarity and the elementary symmetries of a pair do not imply
a circuit. Ito et al.\ \cite[Theorem~1]{Ito} resolved the
specified-pair decision problem. Their Section~5 distinguishes a
nonrecursive description of pairs from the single-entry question
\cite{A48,Qian}. The Physics Commons review \cite{Review} also gives
the exhaustive divisor reduction for the latter. We determine the
shift, bound the list sharply and retain a recursive pair test.

Other versions of multivariate signal processing allow different
signal gates, larger spaces or more general intervening unitaries
\cite{Wolf,Laneve,Low,Shen,Jing}. In particular, the single-qubit
restriction is singled out in \cite[p.~10]{Jing}.
All assertions below concern \eqref{eq:word}. The factor ambiguity
used here is classical in multidimensional Fourier phase retrieval
\cite{Hayes,Bendory,Grohs}. The issue for synthesis is to pin down
the shift, respect both symmetries, and test the resulting finite
family for membership in this circuit model.

\subsection*{Main result}
For $P\ne0$ let $d_j=\max_{k\in\supp P}|k_j|$, $d=(d_1,\ldots,d_m)$
and $D=\sum_jd_j$. For an ordinary polynomial $g$ and a coordinate
bound $b$ put $\rev_b g=y^b g(y^{-1})$. A bar always acts on
coefficients alone.

\begin{theorem}[Projection to the first entry]\label{thm:main}
The following tests are necessary and sufficient for $P$ to occur
in \eqref{eq:word}.
\begin{enumerate}
\item Require $|P(\mathbf1)|=1$, $\iota P=P$,
$\supp P\subset d+2\Z^m$ and $n-D\in2\N_0$, where
$\N_0=\{0,1,\ldots\}$. The first test excludes $P=0$.
For constant $P$ these tests suffice and $Q=0$.
\item Otherwise write $P(a)=a^{-d}p(a^2)$, with $a^2$ taken
coordinatewise. Form the ordinary polynomial
\begin{equation}\label{eq:F}
 F(y)=p(y)\overline p(y)-y^d,\qquad
 F(a^2)=-a^{2d}(1-PP^\star)(a).
\end{equation}
Factor $F$ over $\C$ as $l\prod_{f\in\mathcal I} f^{e_f}$ with
distinct monic primes in a fixed monomial order. Require $l>0$.
Monicity refers to the leading coefficient.
\item Let $Cf=\overline f$, and let $Jf$ be the monic associate of
$\rev_b f$ for $b_j=\deg_{y_j} f$. Take each integer assignment
\begin{equation}\label{eq:alloc}
 0\le k_f\le e_f,\qquad k_f+k_{Cf}=e_f,\qquad k_{Jf}=k_f .
\end{equation}
For each assignment form
\begin{equation}\label{eq:partner}
 h=\sqrt l\prod_{f\in\mathcal I}f^{k_f},\qquad
 Q(a)=a^{-d}h(a^2).
\end{equation}
Keep $Q$ only when $\rev_d h=-h$.
\item Require at least one of these $Q$ to pass the specified-pair
test of \cite[Algorithm~1]{Ito} for $(P,Q,D)$.
\end{enumerate}
All circuit complements at length $n$ are exactly the constant
unit-modulus multiples of the passing representatives. At most
$2^{\lfloor D/2\rfloor}$ representatives reach the pair test.
If any length works, the lengths are precisely $D+2\N_0$.
For algebraic coefficients the procedure terminates in exact
arithmetic and returns a word for each passing representative.
\end{theorem}

The criterion makes sense over $\C$ without a computable presentation
of arbitrary complex numbers. The algorithmic assertion uses
$\K\subset\C$ with specified embeddings. A phase output is an
algebraic point of $\T$, specifying a real angle modulo $2\pi$.

\section{Translation, multiplicity and phase}\label{sec:ambiguity}

Each factor of \eqref{eq:word} has the displayed matrix form and
determinant one. The form is closed under multiplication. Consequently
\begin{equation}\label{eq:norm}
 PP^\star+QQ^\star=1 .
\end{equation}
At $a=\mathbf1$ every signal is the identity. Replacing all variables
by their inverses conjugates the word by $\operatorname{diag}(1,-1)$,
so $\iota P=P$ and $\iota Q=-Q$. This is a simultaneous inversion.
Changing just $a_j$ to $-a_j$ multiplies the word by $(-1)^{r_j}$
if $r_j$ signals use that coordinate. In both entries every exponent
$k_j$ has $|k_j|\le r_j$ and $k_j\equiv r_j\bmod 2$. Thus $r_j-d_j$
is a nonnegative even integer and the first tests follow.

\begin{lemma}[Width without a genericity assumption]\label{lem:width}
For nonzero $G\in L$ denote the minimum and maximum exponents in
coordinate $j$ by $b_j(G),t_j(G)$, and put $w_j=t_j-b_j$.
Both extrema add under multiplication. If $P$ passes the first tests
and is nonconstant, then $R=1-PP^\star\ne0$. Every solution
of $QQ^\star=R$ has $w_j(Q)=2d_j$. If also $\iota Q=-Q$, its two
extrema are $-d_j,d_j$.
\end{lemma}
\begin{proof}
View the factors as Laurent polynomials in $a_j$ over the domain
of Laurent polynomials in the other variables. The two highest
coefficients multiply to a nonzero coefficient, as do the lowest.
It follows that $GG^\star$ has extrema $\pm w_j(G)$.
For $P$ the width is $2d_j$ by inversion. If $d_j>0$ the outer
coefficients survive subtraction from $1$. There is at least one
such $j$, and in every unused variable $R$ is independent of that
variable. The claim follows, since inversion symmetry centers each
nonzero support interval at zero.
\end{proof}

If $R=0$, then \eqref{eq:norm} forces $Q=0$. The same width argument
shows that $P$ is a monomial times a phase, and $\iota P=P$ makes
it a constant. Conversely a constant phase works at length zero.
Padding by two signals will be proved in Section~\ref{sec:pair}.

\subsection*{Direct Laurent factorization}
One can work with the literal residual before passing to squares.
The ring $L$ is a unique factorization domain by localization
of a polynomial ring. Its units are $c a^v$ with $c\ne0$, $v\in\Z^m$,
also seen from widths. To obtain its primes in $R$, clear the coordinate
minima, factor absolutely and ignore monomial units. The involution
$\star$ acts on associate classes. If $e_f$ denotes the multiplicity
in $R=R^\star$, the two multiplicities in a two-element orbit agree.
The multiplicities $k_f$ in $Q$ must satisfy
\[
                    k_f+k_{f^\star}=e_f .
\]
A fixed class requires even multiplicity and contributes half.
A two-element orbit of multiplicity $e$ has $e+1$ splits.

Given a product $G$ of the chosen prime powers, $R/(GG^\star)$ is a
unit fixed by $\star$, hence a nonzero real constant $\lambda$.
Negative $\lambda$ gives no solution. Otherwise every solution in
this allocation has the form
\[
                  \eta\sqrt{\lambda}\,a^vG,\qquad |\eta|=1 .
\]
Containment in the length-$n$ box permits only
$-n-b_j(G)\le v_j\le n-t_j(G)$. Inversion sharpens this to
$2v_j=-b_j(G)-t_j(G)$, so there is at most one shift and a
nonintegral answer is discarded. The full inversion and parity
identities still need checking. This is the factor-flipping principle
of phase retrieval, here applied to a residual that might have no
spectral factor at all.

\begin{lemma}[Phase equivalence]\label{lem:gauge}
If $(P,Q)$ is achievable, then $(P,\eta Q)$ is achievable at the
same length for every $\eta\in\T$.
\end{lemma}
\begin{proof}
Choose $t\in\T$ with $t^2=\eta$. Conjugate $M(P,Q)$ by $D(t)$,
absorbing $D(t)$ at the left and $D(\bar t)$ at the right. This
multiplies the upper right entry by $t^2$ and fixes $P$.
At length zero the entry is zero.
\end{proof}

\subsection*{Factoring after imposing parity}
Now suppose $P$ is nonconstant and passes the first tests.
By Lemma~\ref{lem:width}, the symmetry and parity conditions
on any circuit complement give the unique representations
\begin{equation}\label{eq:ordinary}
 \begin{aligned}
 P(a)&=a^{-d}p(a^2), &\rev_d p&=p,\\
 Q(a)&=a^{-d}h(a^2), &\rev_d h&=-h .
 \end{aligned}
\end{equation}
The exponents of each ordinary polynomial have coordinate minima
zero and maxima $d_j$. Use $\iota P=P$ and $\iota Q=-Q$ to obtain
$P^\star=\overline P$ and $Q^\star=-\overline Q$. Thus, under
\eqref{eq:ordinary}, \eqref{eq:norm} becomes precisely
\begin{equation}\label{eq:factor}
                        h\overline h=F .
\end{equation}
In particular, the minus sign in \eqref{eq:F} is essential.
This deduction takes place in the subring of even exponents after
clearing denominators. It requires no claim that an irreducible
polynomial stays irreducible on replacing $y$ by $a^2$.

By Lemma~\ref{lem:width}, $F$ has multidegree $2d$ and no variable
divisor. Also $\overline F=\rev_{2d}F=F$. On ordinary polynomials
with no variable divisor, reversal in their own multidegrees is
multiplicative, involutive and preserves irreducibility. Indeed,
coordinate minima and maxima add, and a nontrivial factorization
of the reverse would reverse back to one of the original polynomial.
Normalizing the leading coefficient gives the involution $J$ on
monic primes. It commutes with $C$ since conjugation preserves
support. Both preserve $\mathcal I$ and $e_f$.

Unique factorization in \eqref{eq:factor} gives the conjugation
condition in \eqref{eq:alloc} and fixes the modulus of the leading
coefficient of $h$ to $\sqrt l$. Conversely those conditions give
\eqref{eq:factor}. In particular every such product has multidegree
$d$ and no variable divisor. Reversal of $h$ up to a scalar requires
the last equality of \eqref{eq:alloc}. When it holds, the scalar is
$+1$ or $-1$, since applying reversal twice gives $h$.
The test in \eqref{eq:partner} selects the required sign.
Distinct surviving allocations are inequivalent by unique
factorization. This proves exhaustiveness up to the phase of
Lemma~\ref{lem:gauge}.

\begin{proposition}[Size of the list]\label{prop:bound}
After \eqref{eq:alloc}, the number of choices is either zero or
$\prod_{\mathcal O}(e_{\mathcal O}+1)$, where the product is over
orbits of $\langle C,J\rangle$ whose two $J$-orbits are interchanged
by $C$. It is at most $2^{\lfloor D/2\rfloor}$.
\end{proposition}
\begin{proof}
In the orbit of $f$, the exponent is constant on
$B=\{f,Jf\}$. On $CB$ it is the complementary exponent out of
$e=e_f$. The two sets are equal or disjoint. In the first case
the exponent is forced to $e/2$, with failure for odd $e$.
In the second it ranges from $0$ to $e$.

Give a prime $f$ weight $w(f)=\sum_j\deg_{y_j} f$.
An orbit with a free choice contributes $e|B|w(f)$ to the weight
$D$ of $h$, independently of the choice. This is at least $2e$.
Indeed the only exception could have $|B|=w(f)=1$. Then $f=y_j-b$
for $b\ne0$ and $Jf=f$ forces $b=b^{-1}=\pm1$.
This would give $Cf=f$. Summing $2e$ over the free orbits
and using $e+1\le2^e$ proves the bound.
\end{proof}

\section{From a candidate to a word}\label{sec:pair}

We give the specified-pair test explicitly. We also prove its
validity here by examining the vertices of the Newton polytope.
This gives a useful obstruction involving $P$ alone.

\subsection*{Peeling a last signal}
Start at length $D$. At a nonconstant stage, recompute the
coordinate degrees of $P$. For a positive degree $d_j$ write
$P_j^+=[a_j^{d_j}]P$, a polynomial in the remaining variables, and
use the same slice of $Q$. Choose the first $j$ for which
\begin{equation}\label{eq:face}
                 P_j^+=r Q_j^+,\qquad |r|=1 .
\end{equation}
Use a nonzero coefficient of $Q_j^+$ for the ratio and check the
entire slice. Fail if no such index exists. Choose either root
$u^2=r$ and replace the row by
\begin{equation}\label{eq:peel}
 (P',Q')=\bigl(\bar u c(a_j)P-u s(a_j)Q,\ u c(a_j)Q-\bar u s(a_j)P\bigr).
\end{equation}
Record $(j,u)$ and decrease the remaining length by one. Require
the degree sum of the new $P$ to equal the remaining length.
At length zero require $P=u_0\in\T$ constant and $Q=0$.
An inactive coordinate can be skipped. Its slice would be the whole
pair and proportionality is impossible by inversion and $P(\mathbf1)\ne0$.
These are the steps of \cite[Algorithm~1 and Remark~2]{Ito}
specialized to the minimal length. The equality
$M(P',Q')=M(P,Q)D(\bar u)A(a_j^{-1})$ proves soundness by reversal
of the recorded list. We keep the terminal test as an explicit verification.
For this filtered family it also follows from the preceding checks.
The inverse preserves the norm identity and $|P(\mathbf1)|=1$,
so a constant final $P$ is a phase and forces $Q=0$.

\begin{lemma}[Exposed coefficients]\label{lem:vertices}
Any word can be written
\begin{equation}\label{eq:blocks}
 D(u_0) A(a^{v_1}) D(u_1)\cdots A(a^{v_b})D(u_b)
\end{equation}
with $v_i\in\Z^m\setminus\{0\}$ and $u_i^2\notin\{1,-1\}$ for
$1\le i<b$. For $b>0$,
\[
 \Newt(P)=\Newt(Q)=\sum_{i=1}^b[-v_i,v_i],
 \qquad d_j=\sum_{i=1}^b |v_{i,j}| .
\]
Here $\Newt$ is the convex hull of the exponent support and the sum
is Minkowski addition. At a vertex $k$ exposed by a linear functional
$\ell$ nonzero on each $v_i$, set $\sigma_i=\operatorname{sgn}\ell(v_i)$.
Then
\begin{equation}\label{eq:lead}
 k=\sum_i\sigma_i v_i,\qquad
 P_k=\frac{u_0u_b}{2}\prod_{i=1}^{b-1}
       \frac{u_i+\sigma_i\sigma_{i+1}\bar u_i}{2},\qquad
 Q_k=\sigma_b\bar u_b^{\,2} P_k .
\end{equation}
In particular the ratio of any two vertex coefficients of $P$
belongs to $\R\cup\ii\R$.
\end{lemma}
\begin{proof}
The identities $A(z)A(w)=A(zw)$ and
$D(u)A(w)=A(w^\delta)D(u)$ for $\delta=u^2=\pm1$ merge the
two adjacent vectors at any exceptional interior phase, replacing
$v,w$ by $v+\delta w$. Remove zero vectors and combine adjacent
diagonal factors. Each merge reduces the number of blocks.

Write $E_\sigma=(1,\sigma)^{\mathsf T}(1,\sigma)/2$. Since
$A(a^v)=a^v E_++a^{-v}E_-$, every exponent is in the indicated
sum of segments. The indicated signs uniquely maximize $\ell$
among all paths in the product expansion. Multiplying their
rank-one matrices gives \eqref{eq:lead}. No interior factor vanishes,
and each is real or purely imaginary. Every vertex of the sum of
segments can be exposed by such an $\ell$ by a small perturbation.
Thus all vertices survive, even if many nonextreme terms cancel.
Taking coordinate maxima proves the degree formula.
\end{proof}

\begin{proposition}[Length and the greedy choice]\label{prop:greedy}
A realizable pair has a word of length $D$.
Every index passing \eqref{eq:face} at positive degree can be used
last in such a word, with either choice of the square root.
\end{proposition}
\begin{proof}
The case $b=0$ gives a diagonal phase. Otherwise expand a vector
$v$ into $\|v\|_1$ signed coordinate steps in any order, implementing
$A(z^{-1})=D(\ii)A(z)D(-\ii)$. Combining diagonal factors gives a
word of length $\sum_i\|v_i\|_1=D$ by Lemma~\ref{lem:vertices}.
The initial degree bound rules out shorter words.

If $v_{b,j}\ne0$, every path on the $j$th upper face uses last sign
$\sigma_b=\operatorname{sgn} v_{b,j}$. The last rank-one factor
gives \eqref{eq:face} with $r=\sigma_b u_b^2$ term by term.
There is at least one such coordinate. If $v_{b,j}=0$, perturb the
$j$th coordinate functional in two generic directions giving
opposite signs on $v_b$. For small perturbations both maximizing
vertices are on that upper face. Equation \eqref{eq:lead} gives
opposite nonzero ratios there, ruling out \eqref{eq:face}.

For a passing coordinate, negate the entire last vector if needed
by the same diagonal conjugation, changing the final phase factor
to $-\ii u_b$ in that case. Its square is now $r$. Put a positive
$j$ step last. Changing a square root to its negative only adds a
central minus sign, which can be moved to the initial phase.
Peeling therefore leaves a word of length $D-1$. The degree sum
of the prefix is at least $D-1$, since appending this signal
increases each coordinate bound by at most the corresponding unit
step, and the prefix entries have equal coordinate degrees by the
lemma (or the prefix is constant). This proves the required equality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Every realization passes the first tests. Section~\ref{sec:ambiguity}
puts its partner on the list up to a phase, and
Proposition~\ref{prop:greedy} proves that the greedy test succeeds
on this representative. Conversely a successful reduction gives
the desired word by \eqref{eq:peel}, and Lemma~\ref{lem:gauge}
restores any chosen phase. For every $j$,
\[
                       A(a_j)D(\ii)A(a_j)D(-\ii)=I .
\]
Append $(n-D)/2$ such pairs. This works also at $D=0$.
The size bound is Proposition~\ref{prop:bound}. The finite
arithmetic procedures are detailed in Section~\ref{sec:cost}.
\end{proof}

A useful consistency check is transposition of the entire word.
Every elementary matrix is symmetric, so reversing the word fixes
$P$ and sends $Q$ to $-Q^\star=\overline Q$. Thus conjugate
allocations succeed or fail together.

\section{Examples and a first-entry obstruction}\label{sec:examples}

\begin{example}[One response, two orders]\label{ex:two}
Let $m=2$, $a_1=a$, $a_2=b$, and take
\[
 P=\tfrac3{10}(ab+a^{-1}b^{-1})+
       \tfrac{2\ii}{5}(ab^{-1}+a^{-1}b).
\]
The two complements, up to phase, are
\[
 Q_\pm=\tfrac3{10}(ab-a^{-1}b^{-1})
         \ \pm\ \tfrac{2\ii}{5}(ab^{-1}-a^{-1}b).
\]
Indeed $A(a)D((3+4\ii)/5)A(b)$ gives $Q_-$ and transposition
gives $Q_+$. These are inequivalent and exhaust the bound at $D=2$.
In squared variables $x=a^2,y=b^2$ the two monic primes are
$xy-1\pm(4\ii/3)(x-y)$, with $l=9/100$.
Each is irreducible since its two coefficients as a linear polynomial
in $x$ are coprime in $\C[y]$.
\end{example}

\begin{proposition}[Exponentially many passing representatives]\label{prop:sharp}
For $N=2r+1$ and $P=c(a_1)^N$ the list contains exactly $2^r$
phase classes and every one passes.
\end{proposition}
\begin{proof}
Write $X=c(a_1)$, $S=s(a_1)$, $\zeta=e^{2\pi\ii/N}$.
Choose independently $\epsilon_j=\pm1$ for $1\le j\le r$. Put
\[
              Q_\epsilon=S\prod_{j=1}^r (X^2-\zeta^{\epsilon_j j}).
\]
Since $-S^2=1-X^2$ and conjugation supplies precisely the missing
roots of unity, $Q_\epsilon Q_\epsilon^\star=1-X^{2N}$.
The degree, inversion and parity conditions hold. For a single active
variable these conditions and the norm identity suffice
\cite[Section~3.2]{Ito}. To see this directly, at positive degree
the two scalar leading coefficients have equal nonzero modulus
by the highest coefficient in the norm identity. Hence
\eqref{eq:face} holds. Formula \eqref{eq:peel} kills both outer
terms by inversion, decreases the degree by one by parity and
invertibility, and preserves the symmetries with parity switched.
At degree zero the odd entry vanishes. The products above are distinct
up to phase by their different root sets and common leading coefficient
as polynomials in $X^2$ after division by $S$. Proposition~\ref{prop:bound}
gives the reverse inequality.
\end{proof}

This growth is possible with several active variables too.
Replacing $a_1$ by $a_1\cdots a_m$ gives $2^r$ different classes
at $D=m(2r+1)$, since $A(a_1\cdots a_m)=\prod_j A(a_j)$.
The lower bound concerns listing all classes. It does not give a
lower bound of the same order for a decision or a single witness.

\subsection*{A norm-completable response with no word}
N\'emeth, K\"ov\'er, Kulcs\'ar, Mikl\'osi and Gily\'en
\cite[Theorem~4.2]{Nemeth} give an explicit pair of bidegree $(2,2)$.
Ito et al.\ \cite[Section~4]{Ito} exclude that pair at every length.
We ask whether changing its partner can help.

Let $x=a^2$, $y=b^2$, $K=25\sqrt{37\cdot493}$. Define
$P=a^{-2}b^{-2}p(x,y)/K$ and $Q=a^{-2}b^{-2}h(x,y)/K$.
The matrices below have entry $[x^i y^j]$ in row $i$, column $j$,
starting from zero. These are the polynomials of
\cite[Eqs.~(11)--(12)]{Nemeth} in a common scaling.
\begin{equation}\label{eq:bad}
\begin{aligned}
 (p_{ij})&=\begin{pmatrix}
 222&724-496\ii&684+336\ii\\
 -732-48\ii&1384-719\ii&-732-48\ii\\
 684+336\ii&724-496\ii&222
 \end{pmatrix},\\[3pt]
 (h_{ij})&=\begin{pmatrix}
 -222&-724+836\ii&336+684\ii\\
 732+396\ii&0&-732-396\ii\\
 -336-684\ii&724-836\ii&222
 \end{pmatrix}.
\end{aligned}
\end{equation}

\begin{proposition}\label{prop:bad}
This $P$ satisfies all the initial tests at $n=4$ and has exactly
two norm-completing phase classes satisfying the required symmetries.
It is the first entry of no word, even with extra variables or steps.
\end{proposition}
\begin{proof}
The coefficient symmetries are visible in \eqref{eq:bad}.
Multiplication gives
\[
         p\overline p-h\overline h=11\,400\,625\,x^2y^2=K^2x^2y^2 .
\]
Indeed for $0\le i,j\le4$, with out-of-range entries zero, the
coefficient on the left is
\[
 \sum_{u,v=0}^2(p_{uv}\overline{p_{i-u,j-v}}-
 h_{uv}\overline{h_{i-u,j-v}})
 = K^2\,\mathbf1_{\{(i,j)=(2,2)\}} .
\]
Thus the norm test passes. But the two vertex coefficients
$P_{2,-2}$ and $P_{2,2}$ have ratio $(684+336\ii)/222$.
Lemma~\ref{lem:vertices} excludes every word with this $P$.

Here is an independent factor check. Put
$A_0=366+198\ii$, $B_0=168+342\ii$, $C_0=362-418\ii$.
As a quadratic in $x$,
\[
 h/2=(111y^2+C_0y-B_0)x^2+A_0(1-y^2)x+B_0y^2-C_0y-111 .
\]
It is primitive since the leading coefficient is nonzero at $y=\pm1$.
Its discriminant is $b_0(y^4+1)+b_1(y^3+y)+b_2 y^2$, where
\[
 \begin{aligned}
 b_0&=20160-6912\ii,\qquad b_1=-654360-399912\ii,\\
 b_2&=-669900-1040752\ii .
 \end{aligned}
\]
A square in $\C(y)$ would be a polynomial square. A quadratic square
root would be reciprocal or anti-reciprocal, by reversing and
squaring. The latter forces $b_1=0$, the former
$4b_0(b_2-2b_0)-b_1^2=0$. The last expression equals
$-353922048000-586548144000\ii$. Hence $h$ is absolutely irreducible.
It is not associated to $\overline h$, as seen at $(2,2)$ and $(2,0)$.
These are the two possible factors up to scale and both have the
required reversal sign. For either choice $h$ or $\overline h$,
the $(2,2)$ corner fixes the ratio in \eqref{eq:face} to one.
The $(2,0)$ and $(0,2)$ coefficients disagree with those of $p$,
so neither face works. Unused variables cannot help by
Lemma~\ref{lem:width} and Proposition~\ref{prop:greedy}.
\end{proof}

\section{Termination, certificates and cost}\label{sec:cost}

\subsection*{Exact input and absolute factorization}
Use algebraic numbers specified by integer polynomials with isolating
data. Equality, conjugation, real comparison, arithmetic, and extraction
of square roots and all univariate roots are effective in $\K$.
For example one can make a polynomial monic and take its product
over all embeddings of the number field of its coefficients into
$\C$. This gives a nonzero rational polynomial. Isolate its roots
and retain those satisfying the original equation in the specified
embedding, with multiplicities determined by derivatives.
Equivalently, for a finite procedure one can take the product over
independent choices of conjugates of every nonleading coefficient.
The product is rational by symmetry. Standard exact representations
and their costs are discussed in \cite{Johansson}.

We include an elementary factorization bound requiring no multivariate
factorization oracle. Write $B=\prod_j(2d_j+1)$. Omit inactive
coordinates. Send $y_j$ to $t^{b_j}$ with
$b_j=\prod_{i<j}(2d_i+1)$. This substitution is injective on the
coefficient box of multidegree $2d$, with image of degree at most
$B-1$. Every divisor of $F$ lies in this box, by additivity of
coordinate degrees. Normalize the substituted polynomial to be monic
and split it into linear factors. For every submultiset of roots,
decode the monic product and its complementary product by mixed-radix
digits. Retain the split only if the decoded factors multiply to
$F$ up to the recorded scalar in the original ring. In particular,
carries cannot give false positives. Every split is found up to
scalars, since its two factors can be normalized by their univariate
leading coefficients. Recurse on any proper split using the corresponding
root submultisets. Nonconstant factors cannot map to constants.
If no proper split exists, the factor is absolutely irreducible.

This also proves directly that factoring over $\K$ suffices for
the criterion over $\C$. Every complex divisor up to a scalar decodes
from a product of algebraic roots. Thus a solution with arbitrary
complex coefficients implies an algebraic representative. All
operations in \eqref{eq:face} and \eqref{eq:peel}, including the
choices of phase factors, stay in $\K$. No angle itself has to
be algebraic.

\subsection*{A cost bound}
Suppose $t_0$ terms of $P$ are supplied, and let $H$ be the number
of assignments surviving \eqref{eq:alloc}, before checking the sign.
Write $T_{\rm abs}$ for the full cost of absolutely factoring $F$,
including normalizing and collecting multiplicities. Apart from
$T_{\rm abs}$, a conservative bound on coefficient operations and
index work in the nonconstant case is
\begin{equation}\label{eq:cost}
 O\!\left(m(t_0+1)^2+
       m(D+1)^2 B^2 + (H+1)m\big((D+1)B^2+(n+1)B\big)\right).
\end{equation}
Here field operations, conjugation, equality, real sign, and one
square root are counted as individual exact operations. The input
and output must also be read and written. The initial tests can
be applied before allocating dense arrays. There are at most $2D$
prime occurrences. Pairwise identification of their images under
$C,J$ and even naive box convolution fit the first two terms.
One allocation uses at most $D$ prime multiplications. The pair test
has at most $D$ stages, scanning at most $m$ slices of arrays of
size at most $B$ per stage. An inverse step can use one extra
exponent on each side in the selected coordinate. Successful words
can be checked independently by starting at $D(u_0)$ and multiplying
all four Laurent entries by the elementary gates. The core uses
$d_j$ signals of type $j$. In the appended identities, the array
returns to its previous value after each two signals. Thus even this
full check uses $O((n+1)mB)$ operations per word. Constants need
only the initial tests and linear output work for padding.

For the mixed-radix procedure one may take
\[
 T_{\rm abs}\ \le\ T_{\rm split}
               +O\!\left(m(D+1)2^B B^2\right),
\]
where $T_{\rm split}$ charges one complete univariate splitting of
degree at most $B-1$ in the same cost model. Indeed there are at most
$4D-1$ nodes in the splitting tree and at most $2^{B-1}$
indexed subsets at a node. Both univariate products and the
unspecialized check use at most quadratic work in $B$ per subset
with sparse products or enlarged boxes. Appendix~\ref{sec:impl}
describes a different implementation that avoids this subset search.

These are arithmetic bounds. In a bit model one must charge the
actual univariate splits, multiply the remaining operation bounds
by a bound for the largest bit cost of a primitive on the intermediate
representations, and charge exponent and input/output bit lengths.
For a computable majorant in the mixed-radix version, fix a
straight-line operation cap $N$ outside the one split. For example,
with naive multiplication, table lookup and pairwise comparison
one may use
\[
     N=10^4(m+1)^2(t_0+n+2)^4(B+1)^4(2^B+2^D).
\]
This allows $100(B+1)^3$ scalar operations per tested subset at
each node, and the same per prime or pair-test stage per allocation,
with ample room for the initial tests, orbit matching and padding.
For each length up to $N$ enumerate straight-line programs on the
input scalars, the constants $0,1,\ii,2$ and the computed univariate
root list. Allow reuse of all earlier outputs, take both choices
of a square root and omit divisions by zero. For a fixed effective
representation the maximum bit cost $M$ of one primitive over these
finitely many instructions is computable. The scalar computation costs at most
$NM$ bit operations plus the full cost of producing the root list. This deliberately coarse bound
makes no polynomial-time assertion. Both $B$ and the output list
can be exponential, even apart from field extensions.

\subsection*{What certifies a negative answer}
A failed initial test is directly checkable. Otherwise give the
factorization with multiplicities and evidence of absolute
irreducibility for each factor. The verifier can reconstruct
\eqref{eq:alloc}, check reversal and replay \eqref{eq:face}--\eqref{eq:peel}
on every surviving representative. Failure of just one allocated
partner is insufficient. Prime certificates and the complete
negative example in Proposition~\ref{prop:bad} avoid any appeal to
floating-point optimization.

\appendix
\section{Linear algebra for the factorization and its check}\label{sec:impl}

We describe the two exact calculations used for the examples. They
are variants of the logarithmic derivative method for polynomial
factorization and irreducibility, as in the work of Ruppert and
Gao discussed in \cite{Gao}. We give the details so that a
factorization routine working only over the input field cannot
silently weaken the result. All vector spaces below are over $\K$.

\subsection*{A monic coordinate and the squarefree part}
Given a nonconstant polynomial of total degree $r$, make the shear
$y_1=t$, $y_j=z_j+u_jt$ for $j>1$. The coefficient of $t^r$ is the
highest homogeneous part evaluated at $(1,u)$. It is a nonzero
polynomial in $u$, hence nonzero somewhere in $\{0,\ldots,r\}^{m-1}$
by successive univariate interpolation. Divide by that coefficient
to get a monic $f$ in $t$. Every monic factor has $t$-degree equal
to total degree, by additivity of both degrees. In particular every
prime depends on $t$.

For a polynomial $g$, the least-total-degree nonzero $b$ with
$f\mid bg$ is, up to a scalar, $f/\gcd(f,g)$. It can be found as
the first dependence of the columns $Mg\bmod f$ for monomials $M$
in increasing total degree. Remainders use monic division in $t$.
Indeed all solutions are multiples of this one, so at minimal degree
the solution space is one-dimensional. For $g=f_t=\partial_t f$
this gives the squarefree part since the characteristic is zero.
Use that part as $f$ in the next step and reset $r=\deg f$.

\subsection*{Residues separating the absolute components}
For polynomials $g$ of total degree less than $r$ solve the linear
congruences, one per remaining coordinate $z_j$,
\begin{equation}\label{eq:residue}
 f_t(f_t g_j-f_j g_t)-g(f_t f_{tj}-f_j f_{tt})=0 \pmod f .
\end{equation}
Subscripts here denote partial derivatives. For each monic absolute
prime $h\mid f$, the image of $g/f_t$ in the function field of
$h=0$ is defined since $h\nmid f_t$. Equation \eqref{eq:residue}
says exactly that all derivations
$\partial_j-(f_j/f_t)\partial_t$ annihilate this image.
They extend the coordinate derivations of $\K(z)$, since
$f_j/f_t=h_j/h_t$ on that component. Their common constants are
$\K$. Indeed, differentiating the monic minimal polynomial of a
common constant over $\K(z)$ gives relations of smaller degree.
Their coefficients must vanish, so each coefficient of the minimal
polynomial is a rational function with all partial derivatives zero.
In characteristic zero these coefficients lie in $\K$, which is
algebraically closed.

Consequently the solution space is isomorphic to one copy of $\K$
per prime. The map to the tuple of constant values is injective
since a numerator vanishing on all components is divisible by $f$.
It is surjective since $(f/h)h_t$ gives the coordinate vector at $h$.
Thus dimension one certifies irreducibility. Otherwise, for dimension
$k>1$ take a solution $g$ outside the span of $f_t$. Among the columns
\[
                   g^i f_t^{k-i}\bmod f,\qquad i=0,\ldots,k,
\]
the first dependence gives the least-degree monic polynomial
vanishing on all distinct component values. To see this, divide by
$f_t^k$ on each component and use squarefreeness for the converse.
The polynomial is squarefree and has at least two roots. Split it
over $\K$. For each root $\lambda$, $\gcd(f,g-\lambda f_t)$
is exactly the product of the corresponding primes. Use the
preceding dependence calculation for the complementary divisor,
then divide and recurse. Each child has strictly smaller degree.
Undo the shear and obtain multiplicities by repeated exact division
of the original input. Check the reconstructed product. In one active
variable direct univariate splitting suffices.

For example, let $r_0$ be the initial total degree and
$V=\binom{m+(r_0+1)^2}{m}$. All remainders and products in these
linear systems have total degree at most $(r_0+1)^2$. There are at
most $mV$ rows and $V$ columns per system. Monic long division
never increases total degree and takes at most $V$ term eliminations.
With naive dense operations, an ample bound for this implementation is
\[
 O\!\left((m+1)^3(r_0+1)^3 V^4
        +(m+1)(r_0+1)^m V\right)
\]
plus at most $2r_0-1$ univariate splits of degrees at most $r_0$.
Indeed there are at most $2r_0-1$ nodes, with a constant number of
systems per node and one more per edge. This estimate also covers
forming the columns, finding the shear, and undoing it.

\subsection*{An independent test of each proposed prime}
For a factor $h$ of degree $s$ form the space of polynomial vectors
$G$ with $\deg G_i<s$ satisfying
\[
     h(\partial_jG_i-\partial_iG_j)=G_i\partial_jh-G_j\partial_i h .
\]
This says that $\sum_i (G_i/h)\,dy_i$ is closed. Nullity one
suffices to certify absolute irreducibility. Distinct prime factors
would give independent vectors $(h/p)\nabla p$, as is seen by
dividing out the common repeated part and reducing modulo each
prime. A pure power $h=c p^e$, $e>1$, would give the two independent
vectors $\nabla h$ and $\nabla p$.

For completeness an irreducible $h$ does give nullity one.
Make the same linear change of variables, transforming the one-form
with it. In coordinates $(t,z)$ closedness first gives
$G_j h_t=G_t h_j\bmod h$, where $G_t$ now denotes the component
of $G$ in the $t$ direction. On a smooth local chart with $h_t\ne0$
use $(h,z)$ as coordinates. The form is
\[
 \frac{G_t}{h_t}\frac{dh}{h}
  +\sum_j \frac{G_j h_t-G_t h_j}{h h_t}\,dz_j .
\]
The second term is regular there by the divisibility just proved.
Closedness forces the tangential derivatives of $G_t/h_t$ to vanish
on $h=0$, by taking the coefficient of the simple pole. The same
constant-field argument as above shows that the residue is a scalar
$\lambda$. Thus $G-\lambda\nabla h$ vanishes modulo $h$, and the
degree bound forces equality to zero. These computations can equally
be performed in the localization where $h_t$ is invertible.

\section{A second finite search}\label{sec:formal}

The following second construction uses all count vectors and a
branching search in place of greedy reduction. Both constructions
have been formalized in Lean~4.

\subsection*{All count vectors}
Try every vector $b$ of nonnegative counts with $\sum b_j=n$.
For a word using these counts the row has the form
$a^{-b}(p_b(a^2),q_b(a^2))$. A signal of type $j$ increments the count
and multiplies the ordinary row on the right by
\[
 \frac12\begin{pmatrix}y_j+1&y_j-1\\y_j-1&y_j+1\end{pmatrix} D(u).
\]
The difference $p_b\bar p_b-q_b\bar q_b$ starts at $1$ and is
multiplied by $y_j$ at each step, so it equals $y^b$. This uses no
assumption on cancellations. Compute $p_b$ by sending a term of $P$
at exponent $k$ to exponent $(k+b)/2$ whenever the latter is integral
and nonnegative. One may discard a count vector if some term fails
this test. Equivalently use any extension of the inverse exponent map
to the other terms and insist that the final circuit has entry $P$.

For $F_b=p_b\bar p_b-y^b\ne0$ try every submultiset product $g$ of
its irreducible factors, with any fixed normalization of associates.
A possible $q_b$ is $\alpha g$. For any $k$ with $[y^k]F_b\ne0$,
\[
               |\alpha|^2=\frac{[y^k]F_b}{[y^k](g\bar g)} .
\]
Check the denominator, positivity and the full identity. If $F_b=0$,
take only $q_b=0$. This produces a finite cover up to phase even
without computing coordinate widths. For each retained $q_b$ set
$Q(a)=a^{-b}q_b(a^2)$ and test the actual Laurent pair $(P,Q)$ at length $n$. Allowing extra
count vectors cannot cause false acceptance.

\subsection*{Branching on a coefficient}
At remaining length $t>0$ try the same pair at $t-2$ if $t\ge2$.
Also try \eqref{eq:peel} at every coordinate and every unit $u$
satisfying
\[
          u^2=\pm P_k/Q_k\qquad(k\in\supp Q)
\]
for at least one coefficient. Recurse at $t-1$, retaining the word
whenever the shorter search succeeds. At zero use the diagonal test.
Soundness follows from the inverse identities. For completeness,
reduce a realizing word by the merges in Lemma~\ref{lem:vertices}.
If expanding the reduced blocks costs fewer than $t$ steps,
the loss is even by parity, so the first branch works by padding. Otherwise a nonzero last block remains. The lexicographically
largest exponent is obtained by choosing the larger of $v_i,-v_i$
in each block. The same rank-one calculation gives
$P_k/Q_k=\pm u_b^2$. Expanding the final signed step, possibly with
the diagonal conjugation implementing its inverse, yields a last
phase from the trial set. The search therefore finds a word.
All branching sets are finite and every call lowers $t$.

The supplement proves both synthesis theorems over $\C$ without
a pair-test hypothesis. The branching search above is
\texttt{MQSP.recover}. The second, \texttt{MQSP.synthesize}, uses
a single residual at $d$, enumerates submultisets, and takes the
first passing signal. Theorem \texttt{MQSP.spectrum} gives the exact
lengths for real angles. Theorems \texttt{MQSP.synthesize\_classes}
and \texttt{MQSP.synthesize\_matrix} prove coverage up to phase
and identify every returned matrix. Theorem
\texttt{MQSP.nemeth\_obstruction} verifies the norm identity
in \eqref{eq:bad} and excludes its first entry at all lengths.
The orbit count, cost estimates and executable arithmetic are
outside these formal proofs.

\end{document}